\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The mean coalescence time of reversible random walks is less than the maximal commute time},
 pdfauthor={Zackary Loevseth}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\thit}{t_{\mathrm{hit}}}
\newcommand{\tcom}{t_{\mathrm{com}}}
\newcommand{\Tdb}{T_{\mathrm{db}}}
\newcommand{\Tbd}{T_{\mathrm{bd}}}
\newcommand{\Mbar}{\overline{M}}
\newcommand{\ang}[1]{\langle #1\rangle}

\title{The mean coalescence time of reversible random walks\\ is less than the maximal commute time}
\author{Zackary Loevseth\\[2pt]
\small Independent researcher, Los Angeles, CA, USA}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Start a walk from every state of a finite irreducible continuous-time Markov
chain, let the walks move independently, and let walks that meet move
together from then on.  Let $C$ be the time until one walk is left; it has
the law of the consensus time of the voter model started with all opinions
different.  For reversible chains Oliveira proved that $\E C$ is at most a
universal constant times the largest mean hitting time
$\max_{x,y}\E_xH_y$, as Aldous and Fill had asked.  We give a short proof
that $\E C<\max_{x,y}(\E_xH_y+\E_yH_x)$ for every reversible chain, so the
constant can be taken to be $2$; it cannot be less than $1$.  The proof
follows a single opinion of the voter model with an explicit potential.  In
a version for chains that are not reversible the commute time is replaced by
an integrated squared $L^2$ distance between transition densities.  For
voter models on connected simple graphs with $N$ vertices, started with all
types different, we find that the mean number of steps to consensus is at
most $(\frac4{27}+o(1))N^4$ under death--birth updating and at most
$(\frac14+o(1))N^4$ under birth--death updating.  The barbell and the double
star show that these constants are at most $8$ and $4$ times too large.  For
reversible chains we also prove that $\E C\le50\,\tau_0$, where $\tau_0$ is
Kemeny's constant, that a walk started from any state meets an independent
stationary walk in mean time less than $\tau_0$, which is best possible, and that
two independent walks started from any two states meet in mean time at most
$\frac32\tau_0$.  Finally we discuss how sharp the first bound is, and we find the
limit law of the consensus time on double stars under death--birth updating.
The upper bounds stated here for reversible chains and for graphs have also been
proved in Lean.
\end{abstract}

\section{Introduction}

Imagine a network where a random walker starts at every vertex.  Whenever two
walkers meet, they merge and continue as one.  How long does it take until
only one walker remains?  This is closely related to the voter model, where
individuals start with different opinions and randomly copy their neighbors
until everyone agrees.  Aldous and Fill \cite{AF} asked whether the expected
time could always be bounded by a universal constant times the maximum
expected hitting time, and Oliveira \cite{Oli12} proved that such a constant
exists for reversible chains in 2012.  This paper gives an explicit constant
of~$2$, and shows that the constant cannot be smaller than~$1$.

Let $Q=(Q(x,y))$ be the generator of an irreducible continuous-time Markov
chain on a finite set $V$ with $n=|V|\ge2$ states, and let $\pi$ be its
stationary distribution.  Write $\E_x$ for the expectation when the chain
starts at $x$, write $H_y$ for the first time at which it is at $y$, and put
\[
 \thit=\max_{x,y}\E_xH_y,\qquad
 \tcom=\max_{x,y}\bigl(\E_xH_y+\E_yH_x\bigr)\le2\,\thit .
\]
Start one walk from every state.  The walks move independently with
generator $Q$ until two of them are in the same state; from then on these
two move together as one walk.  Let $C$ be the first time at which one walk
is left.  These are \emph{coalescing random walks}, and $C$ is their
\emph{coalescence time}.  In the dual \emph{voter model} every state holds
an opinion, and for $y\ne x$ the state $x$ replaces its opinion by that of
$y$ at rate $Q(x,y)$.  If all opinions are different at time $0$, then the
time to consensus has the same law as $C$; see Holley and Liggett
\cite{HL75} and Aldous and Fill \cite[Chapter~14]{AF}.  Indeed, let
independent Poisson processes with rates $Q(x,y)$ produce arrows from $x$ to
$y$.  Walks that follow the arrows are coalescing random walks.  In the voter
model the opinion of $x$ at time $t$ comes from the state that one reaches
from $x$ by following the arrows backwards in time from $t$ to $0$, and the
law of the arrows in $[0,t]$ does not change when time is reversed.

Oliveira's theorem \cite[Theorem~1.1]{Oli12} says that $\E C$ is at most an
absolute constant times $\thit$ for every finite irreducible reversible chain;
Aldous and Fill had asked for a proof of this for random walks on graphs
\cite[Open Problem~14.13]{AF}.  The theorem does not name the constant, and
Schubr \cite[Question~7.3]{Sch2} asked for an explicit one.  The explicit bound $\E C\le e(\log n+2)\,\thit$ had been known before
\cite[Proposition~14.11]{AF}.

\begin{theorem}\label{thm:main}
If $Q$ is reversible, then
\[
 \E C\;\le\;\Bigl(1-\frac23\sum_{x\in V}\pi_x^3\Bigr)\,\tcom
 \;<\;\tcom\;\le\;2\,\thit .
\]
\end{theorem}

The constant $2$ in front of $\thit$ cannot be replaced by a number below
$1$.  For the walk on the complete graph that jumps at rate $1$ to a
uniformly random other vertex, $\E C=(n-1)^2/n$, while $\thit=n-1$ and
$\tcom=2(n-1)$ \cite[Section~14.3]{AF}.  Section~\ref{sec:sharp} discusses
what the best constant might be.

The proof of Theorem~\ref{thm:main} looks at one opinion at a time.  Let $A_t$
be the set of states that hold a given opinion at time $t$.  We bound the mean of
$\int_0^\infty\pi(A_t)\one\{A_t\ne V\}\,dt$ by an explicit potential, the sum
of an electrical energy and an entropy, and then we add up over the
opinions.  The bound therefore holds for any initial opinions
(Remark~\ref{rem:initial}).  Reversibility enters only through the choice of
the energy, and Section~\ref{sec:nonrev} gives a version for every finite
irreducible chain.

\paragraph{Voter models on graphs.}
Let $G$ be a connected simple graph with $N\ge2$ vertices, and let every
vertex start with its own type.  In one step of \emph{death--birth} updating
a uniformly random vertex adopts the type of a uniformly random neighbor.
In one step of \emph{birth--death} updating a uniformly random vertex gives
its type to a uniformly random neighbor.  Let $\Tdb(G)$ and $\Tbd(G)$ be the
mean numbers of steps until one type is left.  Brewster et al.\ \cite{BSR}
studied these times as a measure of how long a structured population
maintains its diversity.  They proved $\Tdb(G)=O(N^5\log N)$ and
$\Tbd(G)=O(N^6\log N)$ for all graphs, gave examples of order $N^4$ for both
rules, and left the gaps open.  Schubr \cite[Theorem~1.3 and Remark~6.2]{Sch2}
deduced from Oliveira's theorem that both times are $O(N^4)$ for all graphs,
with a constant that is not explicit.

\begin{theorem}\label{thm:graphs}
For every connected simple graph $G$ with $N\ge2$ vertices,
\[
 \Tdb(G)<\Bigl(\frac{4}{27}+\frac3N\Bigr)N^4,\qquad
 \Tbd(G)<\frac94N^4,\qquad
 \Tbd(G)<\Bigl(\frac14+\frac9{N^{1/3}}+\frac9{N^{2/3}}\Bigr)N^4 .
\]
\end{theorem}

The number $\frac4{27}$ comes from the commute times of the simple random walk,
which are at most $(\frac4{27}+o(1))N^3$ by Coppersmith, Feige and Shearer
\cite{CFS}; we include a short proof with an explicit error term.  The bound
$\frac94N^4$ uses an estimate of resistances by Schubr \cite[Section~6]{Sch2}
with a better constant.  The third bound is better than the second one from
$N=153$ on; in version~1 of this paper it had the error term $O(N^{-1/6})$
instead of the two explicit ones.

Two families show how far the theorem is from the truth.  A \emph{barbell}
consists of two cliques joined by a path; if each of the three parts has
$N/3+O(1)$ vertices, then $\Tdb\ge(\frac1{54}-O(\frac1N))N^4$
(Proposition~\ref{prop:barbell}).  A \emph{double star} consists of two
adjacent hubs with equally many leaves, and there
$\Tbd=(\frac1{16}+o(1))N^4$ \cite[Theorem~1.1]{Sch2}.  So the leading constants
$\frac4{27}$ and $\frac14$ are at most $8$ and $4$ times too large.
Computations suggest that barbells and double stars are the slowest graphs for
the two rules \cite{IM14,BSR}, and Schubr \cite[Question~7.3]{Sch2} asked
whether $\frac1{16}$ is the right constant for birth--death updating.

\paragraph{Average hitting times.}
The time $\thit$ can be large because of one state that is hard to find and
carries almost no mass.  \emph{Kemeny's constant}
$\tau_0=\sum_y\pi_y\E_xH_y$, which does not depend on $x$, weights the mean
hitting time of each state by its mass.

\begin{theorem}\label{thm:kemeny}
If $Q$ is reversible, then $\E C\le50\,\tau_0$.
\end{theorem}

For first meetings we have small constants.  Let $Q$ be reversible.  Two
independent stationary walks meet in mean time at most $\tau_0/2$
(Proposition~\ref{prop:pair}), and the first meeting of any two of $k$ such
walks takes mean time at most $\tau_0/(k(k-1))$
(Proposition~\ref{prop:kwalks}).  If only one of two independent walks is
stationary and the other starts from a given state, they meet in mean time less
than $\tau_0$, and here the constant $1$ is best possible
(Proposition~\ref{prop:one}).  If they start from any two states, they meet in
mean time at most $\frac32\tau_0$ (Proposition~\ref{prop:any}).
Aldous and Fill proved the last statement with an absolute constant and
asked for a small one \cite[Section~14.2]{AF}.  None of these bounds holds
without reversibility; see the end of Section~\ref{sec:nonrev}.  In
Theorem~\ref{thm:kemeny} one cannot replace $\tau_0$ by the mean meeting time of two stationary walks: Shmalo
\cite{ShmC} constructed reversible chains, with uniform $\pi$, for which the
ratio of $\E C$ to that time is unbounded.

\paragraph{Other work.}
Cox \cite{Cox89} found the asymptotics of $\E C$ on the torus.  Under mixing
conditions Oliveira \cite{Oli13} showed that $C$, divided by the mean meeting
time of two stationary walks, has nearly the same law as on the complete
graph, and that its mean is then close to $2$.  For synchronous walks in discrete time
there are bounds by Cooper, Els\"asser, Ono and Radzik \cite{CEOR},
Berenbrink, Giakkoupis, Kermarrec and Mallmann-Trenn \cite{BGKM}, Kanade,
Mallmann-Trenn and Sauerwald \cite{KMS}, and Oliveira and Peres \cite{OP},
whose results include a discrete-time version of Oliveira's theorem.
Coppersmith, Tetali and Winkler \cite{CTW} considered two walks on a graph with
$N$ vertices when an adversary decides in each step which of them moves; in the
worst case the mean number of steps until they meet is $(\frac4{27}+o(1))N^3$.

\paragraph{Organization.}
Section~\ref{sec:proof} proves Theorem~\ref{thm:main}, and
Section~\ref{sec:nonrev} removes reversibility.  Section~\ref{sec:two} is
about first meetings, Section~\ref{sec:graphs} about graphs, and
Section~\ref{sec:kemeny} about Kemeny's constant.  Section~\ref{sec:sharp}
discusses the sharpness of Theorem~\ref{thm:main}.  Section~\ref{sec:double} finds the
limit law of the consensus time on double stars under death--birth updating.
The end of the paper says which of the results have also been proved in Lean.

\paragraph{New in version 2.}
The new results for reversible chains are expressed in terms of Kemeny's
constant~$\tau_0$, which represents the average expected time to reach a state
sampled from the stationary distribution.  If one walker starts anywhere and
the other starts from the stationary distribution, their expected meeting time
is at most Kemeny's constant, and this bound is sharp
(Proposition~\ref{prop:one}).  If both start at arbitrary states, the bound
improves from $6$ in version~1 to $1.5$ times Kemeny's constant
(Proposition~\ref{prop:any}), and I also establish a bound for the first
meeting among several walkers initialized independently from the stationary
distribution (Proposition~\ref{prop:kwalks}).  The main upper bounds have now
been formally verified in Lean; no results from version~1 required correction.

\section{One opinion of the voter model}\label{sec:proof}

In this section $Q$ is reversible.  Put $c(x,y)=\pi_xQ(x,y)=c(y,x)$ for
$x\ne y$, and for $f\colon V\to\R$ let
\[
 Lf(x)=\sum_{y\ne x}c(x,y)\bigl(f(x)-f(y)\bigr),\qquad\text{so that}\quad
 \sum_xf(x)Lf(x)=\frac12\sum_{x\ne y}c(x,y)\bigl(f(x)-f(y)\bigr)^2 .
\]
Since $Q$ is irreducible, $Lf=0$ only for constant $f$, and $L$ maps
$\R^V$ onto the space of vectors $\rho$ with $\sum_x\rho(x)=0$.  For such
$\rho$ define the energy
\[
 \cE(\rho)=\sum_x\rho(x)f(x),\qquad\text{where } Lf=\rho .
\]
It does not depend on the choice of $f$, it is a positive definite quadratic
form, and hence $\sqrt{\cE}$ is a norm.  We write $\cE(\rho,\sigma)$ for the
bilinear form, $\delta_x$ for the unit mass at $x$, and
$R(x,y)=\cE(\delta_x-\delta_y)$.

\begin{lemma}\label{lem:energy}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $R(x,y)=\E_xH_y+\E_yH_x$.
\item $\cE(\mu-\nu)\le\tcom$ for all probability vectors $\mu,\nu$ on $V$.
\item $R$ is a metric, and $R(x,y)\le1/c(x,y)$ if $c(x,y)>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
The function $h_y(x)=\E_xH_y$ satisfies $Qh_y(x)=-1$ for $x\ne y$.  Hence
$Lh_y(x)=\pi_x$ for $x\ne y$, and since the entries of $Lh_y$ add up to $0$,
$Lh_y=\pi-\delta_y$.  So $L(h_y-h_x)=\delta_x-\delta_y$ and
$\cE(\delta_x-\delta_y)=(h_y-h_x)(x)-(h_y-h_x)(y)=h_y(x)+h_x(y)$, which is
(a).  For (b) write
$\mu-\nu=\sum_{x,y}\mu(x)\nu(y)(\delta_x-\delta_y)$ and use the triangle
inequality for $\sqrt{\cE}$.  In (c) the triangle inequality for $R$ follows
from (a) and $\E_xH_z\le\E_xH_y+\E_yH_z$.  If $Lf=\delta_x-\delta_y$, then
$R(x,y)=f(x)-f(y)=\sum_zf(z)Lf(z)\ge c(x,y)(f(x)-f(y))^2=c(x,y)R(x,y)^2$.
\end{proof}

Fix one opinion of the voter model and let $A_t$ be the set of states that
hold it at time $t$.  This is a Markov chain on the subsets of $V$.  A state
$u\in A$ leaves $A$ at rate $\sum_{v\notin A}Q(u,v)$, a state $v\notin A$
joins $A$ at rate $\sum_{u\in A}Q(v,u)$, and $\emptyset$ and $V$ are
absorbing.  Let $\cG$ be its generator.  For $A\subseteq V$ with $A\ne V$ put
\[
 \eta_A(x)=\pi_x\bigl(\one\{x\in A\}-\pi(A)\bigr),\qquad
 \Psi(A)=\frac{\cE(\eta_A)}{2(1-\pi(A))}
 -\tcom\,(1-\pi(A))\ln(1-\pi(A)),
\]
and $\Psi(V)=0$.  Then $\Psi\ge0$ and $\Psi(\emptyset)=0$.

\begin{proposition}\label{prop:drift}
We have $\cG\Psi(A)\le-\pi(A)$ for every $A\ne V$.  Consequently
\[
 \E_A\int_0^\infty\pi(A_t)\,\one\{A_t\ne V\}\,dt\;\le\;\Psi(A).
\]
\end{proposition}

\begin{proof}
For $A=\emptyset$ both sides of the first claim are $0$.  Let
$A\ne\emptyset,V$ and write $\eta=\eta_A$, $p=\pi(A)$, $q=1-p$.  We compare
$\Psi$ at neighboring sets by moving the mass of one state gradually.

\emph{A state $u\in A$ leaves.}  For $0\le d\le\pi_u$ put $t=q+d$ and
\[
 \varphi_u(d)=\frac{\cE\bigl(\eta-d(\delta_u-\pi)\bigr)}{2t}-\tcom\,t\ln t .
\]
Then $\varphi_u(0)=\Psi(A)$ and $\varphi_u(\pi_u)=\Psi(A\setminus\{u\})$,
because $\eta_{A\setminus\{u\}}=\eta-\pi_u(\delta_u-\pi)$.  Let
$\theta=\pi-\delta_u$ and
$\zeta=\sum_{x\notin A}\pi_x(\delta_x-\delta_u)$.  Then $\eta=q\theta-\zeta$,
so $\eta-d(\delta_u-\pi)=t\theta-\zeta$ and
\begin{equation}\label{eq:second}
 \varphi_u(d)=\frac t2\,\cE(\theta)-\cE(\theta,\zeta)
 +\frac{\cE(\zeta)}{2t}-\tcom\,t\ln t,\qquad
 \varphi_u''(d)=\frac{\cE(\zeta)}{t^3}-\frac{\tcom}{t}.
\end{equation}
Now $\zeta=q(\nu-\delta_u)$, where $\nu$ is $\pi$ conditioned on
$V\setminus A$.  By Lemma~\ref{lem:energy}(b),
$\cE(\zeta)\le q^2\tcom\le t^2\tcom$.  So $\varphi_u$ is concave and
\begin{equation}\label{eq:leave}
 \Psi(A\setminus\{u\})-\Psi(A)\le\pi_u\,\varphi_u'(0).
\end{equation}

\emph{A state $v\notin A$ joins.}  For $0\le d<q$ with $d\le\pi_v$ put
$t=q-d$ and
$\varphi_v(d)=\cE(\eta+d(\delta_v-\pi))/(2t)-\tcom\,t\ln t$.  With
$\theta=\pi-\delta_v$ and $\zeta=\sum_{x\notin A}\pi_x(\delta_x-\delta_v)$ we
have $\eta+d(\delta_v-\pi)=t\theta-\zeta$, and \eqref{eq:second} holds with
$v$ in place of $u$.  The term $x=v$ of $\zeta$ vanishes.  Hence
$\zeta=(q-\pi_v)(\nu-\delta_v)$ with a probability vector $\nu$, and
$\cE(\zeta)\le(q-\pi_v)^2\tcom\le t^2\tcom$.  So $\varphi_v$ is concave.  If
$V\setminus A\ne\{v\}$, then $\varphi_v(\pi_v)=\Psi(A\cup\{v\})$.  If
$V\setminus A=\{v\}$, then $\zeta=0$ and $\varphi_v(d)\to0=\Psi(V)$ as
$d\to\pi_v$.  In both cases
\begin{equation}\label{eq:join}
 \Psi(A\cup\{v\})-\Psi(A)\le\pi_v\,\varphi_v'(0).
\end{equation}

\emph{The slopes.}  Let $\psi$ be the solution of $L\psi=\eta$ with
$\sum_x\pi_x\psi(x)=0$.  Then $\cE(\eta,\delta_x-\pi)=\psi(x)$, and
\[
 \varphi_u'(0)=-\frac{\psi(u)}q+\kappa,\qquad
 \varphi_v'(0)=\frac{\psi(v)}q-\kappa,\qquad
 \kappa=-\frac{\cE(\eta)}{2q^2}-\tcom(1+\ln q),
\]
with the same $\kappa$ for all $u\in A$ and all $v\notin A$.  By
\eqref{eq:leave}, \eqref{eq:join} and reversibility,
\[
 \cG\Psi(A)\le\sum_{u\in A,\,v\notin A}c(u,v)
 \bigl(\varphi_u'(0)+\varphi_v'(0)\bigr)
 =-\frac1q\sum_{u\in A}\sum_{v\notin A}c(u,v)\bigl(\psi(u)-\psi(v)\bigr)
 =-\frac1q\sum_{u\in A}L\psi(u).
\]
The last sum is $\sum_{u\in A}\eta(u)=p-p^2=pq$, so $\cG\Psi(A)\le-p$.

For the second claim, Dynkin's formula gives
$\E_A\int_0^T\pi(A_t)\one\{A_t\ne V\}\,dt\le\Psi(A)-\E_A\Psi(A_T)\le\Psi(A)$
for every $T$.  Let $T\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Start the voter model with $n$ different opinions, and let $A^x_t$ be the set
of states that hold the opinion of $x$ at time $t$.  Before consensus no
opinion is held by all states, and the numbers $\pi(A^x_t)$ add up to $1$.
After consensus every $A^x_t$ is $\emptyset$ or $V$.  So, with $C$ the
consensus time,
\[
 \one\{t<C\}=\sum_{x\in V}\pi(A^x_t)\,\one\{A^x_t\ne V\}.
\]
Taking expectations, integrating over $t$ and using
Proposition~\ref{prop:drift} we get $\E C\le\sum_x\Psi(\{x\})$.  Let $\nu$ be
$\pi$ conditioned on $V\setminus\{x\}$.  Then
$\eta_{\{x\}}=\pi_x(\delta_x-\pi)=\pi_x(1-\pi_x)(\delta_x-\nu)$, so
$\cE(\eta_{\{x\}})\le\pi_x^2(1-\pi_x)^2\,\tcom$ and
\[
 \frac{\Psi(\{x\})}{\tcom}\le\frac{\pi_x^2(1-\pi_x)}2-(1-\pi_x)\ln(1-\pi_x).
\]
For $0<s<1$ we have $-(1-s)\ln(1-s)=s-\sum_{k\ge2}\frac{s^k}{k(k-1)}$, and
therefore
\[
 \frac{s^2(1-s)}2-(1-s)\ln(1-s)
 =s-\frac23s^3-\sum_{k\ge4}\frac{s^k}{k(k-1)}\le s-\frac23s^3 .
\]
Put $s=\pi_x$ and sum over $x$.
\end{proof}

\begin{remark}\label{rem:initial}
Let the voter model start from arbitrary opinions, let $A_1,\dots,A_m$ be the
sets of states that share an opinion, $m\ge2$, and let $T$ be the time to
consensus.  The same argument gives
$\E T\le\sum_i\Psi(A_i)\le\bigl(1-\frac23\sum_i\pi(A_i)^3\bigr)\tcom$,
because $\eta_A=\pi(A)(1-\pi(A))(\mu-\nu)$ where $\mu$ and $\nu$ are $\pi$
conditioned on $A$ and on $V\setminus A$.
\end{remark}

\section{Chains that are not reversible}\label{sec:nonrev}

Now let $Q$ be irreducible but not necessarily reversible, with semigroup
$P_s=e^{sQ}$.  Let $\|\cdot\|$ and $\ang{\cdot,\cdot}$ be the norm and the
inner product of $L^2(\pi)$.  For a vector $\rho$ with $\sum_x\rho(x)=0$ let
$r(x)=\rho(x)/\pi_x$ and put
\[
 \cE_Q(\rho)=2\int_0^\infty\|P_sr\|^2\,ds .
\]
The integral is finite, because $r$ has mean $0$ under $\pi$ and so $P_sr\to0$
exponentially fast.  Again $\sqrt{\cE_Q}$ is a norm.  If $Q$ is reversible,
then $\|P_sr\|^2=\ang{r,P_{2s}r}$, hence $\cE_Q(\rho)=\ang{r,f}$ with
$-Qf=r$, and $\cE_Q=\cE$.

Let $\widehat p_s(x,z)$ be the density at $z$, with respect to $\pi$, of the
law at time $s$ of the time-reversed chain started at $x$.  Then
$\widehat p_s(x,z)=P_s(z,x)/\pi_x$, and
\[
 R_Q(x,y):=\cE_Q(\delta_x-\delta_y)
 =2\int_0^\infty\sum_z\pi_z\bigl(\widehat p_s(x,z)-\widehat p_s(y,z)\bigr)^2ds
\]
is twice an integrated squared distance in $L^2(\pi)$.

\begin{theorem}\label{thm:nonrev}
For every finite irreducible chain,
$\E C\le\bigl(1-\frac23\sum_x\pi_x^3\bigr)\max_{x,y}R_Q(x,y)$.
\end{theorem}

\begin{proof}
Define $\Psi$ as in Section~\ref{sec:proof} with $\cE_Q$ in place of $\cE$
and $R^*=\max_{x,y}R_Q(x,y)$ in place of $\tcom$.  Lemma~\ref{lem:energy}(b)
and the two concavity arguments use only that $\sqrt{\cE_Q}$ is a norm that
comes from a bilinear form.  Let $A\ne\emptyset,V$ and write $p=\pi(A)$,
$q=1-p$ and $f=\one_A-p$, so that $\eta_A(x)=\pi_xf(x)$.  Then
\eqref{eq:leave} and \eqref{eq:join} hold, with slopes
\[
 \varphi_u'(0)=-\frac{\psi(u)}q+\kappa\ (u\in A),\qquad
 \varphi_v'(0)=\frac{\psi(v)}q-\kappa\ (v\notin A),\qquad
 \psi=2\int_0^\infty P_s^*P_sf\,ds,
\]
where $P_s^*$ is the adjoint of $P_s$ in $L^2(\pi)$.  Note that $\psi$ has mean
$0$.  Since $u$ leaves $A$ at rate $\sum_{v\notin A}Q(u,v)$ and $v$ joins at rate
$\sum_{u\in A}Q(v,u)$, we get
\[
 \cG\Psi(A)\le\kappa\sum_{u\in A,v\notin A}
 \bigl(\pi_uQ(u,v)-\pi_vQ(v,u)\bigr)
 +\frac1q\sum_{u\in A,v\notin A}
 \bigl(\pi_vQ(v,u)\psi(v)-\pi_uQ(u,v)\psi(u)\bigr).
\]
The first sum is $0$, because $\pi$ is stationary.  The second sum is
$\ang{\psi,Q\one_A}=\ang{\psi,Qf}$, and
\[
 \ang{\psi,Qf}=2\int_0^\infty\ang{P_sf,P_sQf}\,ds
 =\int_0^\infty\frac{d}{ds}\|P_sf\|^2\,ds=-\|f\|^2=-pq .
\]
So again $\cG\Psi(A)\le-p$, and the proof of Theorem~\ref{thm:main} applies
without change.
\end{proof}

If $Q$ commutes with its time reversal $\widehat Q$, as it does for every
random walk on a finite abelian group, then
$P_s^*P_s=e^{s(Q+\widehat Q)}$, so $\cE_Q$ is the energy of the reversible
chain with generator $\frac12(Q+\widehat Q)$, and
Theorem~\ref{thm:nonrev} bounds $\E C$ by the maximal commute time of that
chain.  Without reversibility $\E C$ is not bounded by a multiple of $\thit$,
and not by a multiple of $\tau_0\le\thit$ either.  This is shown by the directed cycle,
which is Aldous's example \cite[Example~2]{Ald} of a chain whose meeting times are much
longer than its hitting times.  The walk moves one step clockwise at rate $1$.  Then
$\thit=n-1$ and
$\tau_0=\frac12(n-1)$, but two walks at distance $d$ meet after mean time
$d(n-d)/2$, and two stationary walks after mean time $\frac1{12}(n^2-1)$.  For every fixed
$k$ the first meeting of $k$ stationary walks takes mean time of order $n^2$ as well.  Indeed,
with a probability that does not tend to $0$ they start at distances of at least
$\frac n{2k}$ from each other, and the difference of two of them is a symmetric random walk
with jump rate $2$, which needs a time of order $n^2$ to go so far.

\section{First meetings}\label{sec:two}

Let $Q$ be reversible again, and put $g(x)=\E_\pi H_x=\sum_y\pi_y\E_yH_x$.
Then $\tau_0=\sum_x\pi_xg(x)$.  Let $p_t(x,y)=P_t(x,y)/\pi_y=p_t(y,x)$ and
\[
 G(x,y)=\int_0^\infty\bigl(p_t(x,y)-1\bigr)\,dt .
\]
Then $G$ is symmetric, $\sum_y\pi_yG(x,y)=0$, and in the first variable
$QG(\cdot,y)=1-\one_{\{y\}}/\pi_y$.  The function $G(y,y)-G(\cdot,y)$
vanishes at $y$, and $Q$ maps it to $-1$ everywhere else.  So it equals
$x\mapsto\E_xH_y$, and averaging over $\pi$ gives $G(y,y)=g(y)$.  Hence
\begin{equation}\label{eq:G}
 G(x,y)=g(y)-\E_xH_y .
\end{equation}

\begin{proposition}\label{prop:pair}
Let $\Mbar$ be the mean time at which two independent walks, both started
from $\pi$, are first in the same state, and let $\nu$ be the law of that
state.  Then
\[
 \Mbar=\frac12\sum_x\nu_x\,\E_\pi H_x\;\le\;\frac{\tau_0}2 ,
\]
with equality if and only if $\E_\pi H_x$ is the same for all $x$.
\end{proposition}

The identity also follows from the martingale argument of Aldous and Fill
\cite[Proposition~14.5]{AF}.  They used it to show that the mean meeting time
from any two states is at most $\thit$, and that it equals $\frac12\E_xH_y$ for
chains with enough symmetry.

\begin{proof}
Let $m(x,y)$ be the mean meeting time from $(x,y)$, let $Q_1$ and $Q_2$ be
$Q$ acting on the first and on the second variable, and put
$Q_{12}=Q_1+Q_2$.  This is the generator of the pair of independent walks.
It is reversible for $\pi\otimes\pi$.  Off the diagonal $Q_{12}m=-1$, and we
define $\sigma$ by $Q_{12}m(x,x)=-1+\sigma_x/\pi_x^2$.

We claim that $\sigma=\nu$.  Let $f$ be a function on $V$ and let $w(x,y)$ be
the mean of $f$ at the meeting place of walks from $x$ and $y$.  Then
$Q_{12}w=0$ off the diagonal, and $m=0$ on the diagonal.  So
\[
 0=\sum_{x,y}\pi_x\pi_y\,m\,Q_{12}w=\sum_{x,y}\pi_x\pi_y\,w\,Q_{12}m
 =-\sum_x\nu_xf(x)+\sum_x\sigma_xf(x).
\]

By the properties of $G$, $Q_{12}(\frac12G)(x,y)=1-\one\{x=y\}/\pi_x$.
Integrating by parts once more,
\[
 \frac12\sum_x\nu_xG(x,x)=\sum_{x,y}\pi_x\pi_y\,\tfrac12G\,Q_{12}m
 =\sum_{x,y}\pi_x\pi_y\,m\,Q_{12}(\tfrac12G)=\Mbar ,
\]
where we used $\sum_{x,y}\pi_x\pi_yG(x,y)=0$ and $m(x,x)=0$.  This is the
identity.  Finally let $w=m+\frac12G$.  Then
$Q_{12}w(x,y)=\one\{x=y\}(\nu_x/\pi_x^2-1/\pi_x)$, and
\[
 0\le-\sum_{x,y}\pi_x\pi_y\,w\,Q_{12}w
 =\frac12\sum_x(\pi_x-\nu_x)\,G(x,x)=\frac{\tau_0}2-\Mbar .
\]
Equality holds only if $w$ is constant, and then $w(x,x)=\frac12g(x)$ is
constant.  Conversely, if $g$ is constant, then the identity gives
$\Mbar=\tau_0/2$.
\end{proof}

By Lemma~\ref{lem:energy}(a),
$\tau_0=\frac12\sum_{x,y}\pi_x\pi_yR(x,y)\le\frac12(1-\sum_x\pi_x^2)\tcom$.
So Proposition~\ref{prop:pair} implies
\begin{equation}\label{eq:pairR}
 \Mbar\le\frac14\Bigl(1-\sum_x\pi_x^2\Bigr)\tcom .
\end{equation}

The bound of Proposition~\ref{prop:pair} is the case $k=2$ of the following one.

\begin{proposition}\label{prop:kwalks}
Let $k\ge2$, and let $T_k$ be the first time at which two of $k$ independent
walks, all started from $\pi$, are in the same state.  Then
\[
 \E T_k\;\le\;\frac{\tau_0}{k(k-1)} .
\]
\end{proposition}

For fixed $k$ the constant is best possible: on the complete graph with $n$
vertices the quotient of the two sides tends to $1$ as $n\to\infty$.

\begin{proof}
Let $\Pi=\pi^{\otimes k}$, let $Q_i$ be $Q$ acting on the $i$-th variable, and
let $\mathcal Q=Q_1+\dots+Q_k$, the generator of $k$ independent walks.  It is
reversible for $\Pi$.  Let $\partial\subset V^k$ be the set of all $x$ with
$x_i=x_j$ for some $i<j$, and let $u(x)$ be the mean of $T_k$ if the walks start
from $x$.  So $u=0$ on $\partial$, and $\mathcal Qu=-1$ off $\partial$.  Put
\[
 \Phi(x)=\frac1{k(k-1)}\sum_{i<j}G(x_i,x_j),\qquad\text{so that}\quad
 \mathcal Q\Phi(x)=1-\frac2{k(k-1)}\sum_{i<j}\frac{\one\{x_i=x_j\}}{\pi_{x_i}} .
\]
Then $w=u+\Phi$ satisfies $\mathcal Qw=0$ off $\partial$ and $w=\Phi$ on
$\partial$.  Since $\sum_x\Pi_x\Phi(x)=0$ and $u=0$ on $\partial$,
\begin{align*}
 0&\le-\sum_x\Pi_x\,w\,\mathcal Qw=-\sum_x\Pi_x\,\Phi\,\mathcal Qw
 =-\sum_x\Pi_x\,w\,\mathcal Q\Phi\\
 &=-\E T_k+\frac2{k(k-1)}\sum_{i<j}\sum_x\Pi_x\,
 \frac{\one\{x_i=x_j\}}{\pi_{x_i}}\,\Phi(x).
\end{align*}
For fixed $i<j$ the sum over $x$ is the mean of $\Phi$ if $x_i=x_j$ has law $\pi$
and the other coordinates have law $\pi$ too, independently of it and of each
other.  Since $\sum_y\pi_yG(x,y)=0$, only the term $G(x_i,x_j)=g(x_i)$ of $\Phi$
contributes.  So this mean is $\tau_0/(k(k-1))$, and there are $k(k-1)/2$ pairs
$i<j$.
\end{proof}

Now let one of two independent walks start from a given state, or from a given
law.  For $f,h\colon V\to\R$ let
\[
 \cD(f,h)=-\sum_x\pi_xf(x)Qh(x)
 =\frac12\sum_{x\ne y}\pi_xQ(x,y)\bigl(f(x)-f(y)\bigr)\bigl(h(x)-h(y)\bigr).
\]

\begin{proposition}\label{prop:one}
Let $F(a)$ be the mean time at which a walk from $a$ and an independent
stationary walk are first in the same state.  For every $a\in V$
\[
 F(a)\;\le\;\frac{\tau_0}2
 +\frac14\sum_{x,y}\pi_x\pi_y\,\bigl|\E_xH_a-\E_yH_a\bigr|\;<\;\tau_0 .
\]
More generally, let $\mu$ be a probability vector on $V$ and $t\ge0$ a number with
$\sum_x\mu_xG(x,z)\ge-t$ for all $z\in V$.  Then
$\sum_x\mu_xF(x)\le\frac12(\tau_0+t)$.
\end{proposition}

The constant $1$ is best possible.  If $V=\{1,2\}$, then two walks in different
states meet at the first jump of either, so $F(1)=\pi_2/(Q(1,2)+Q(2,1))=\pi_2\tau_0$,
and $\pi_2$ can be as close to $1$ as we like.

\begin{proof}
We use $m$, $\nu$, $Q_{12}$ and $w=m+\frac12G$ from the proof of
Proposition~\ref{prop:pair}.  There we have seen that
$Q_{12}m(x,y)=-1+\one\{x=y\}\,\nu_x/\pi_x^2$.  Multiply by
$\pi_y$ and sum over $y$.  The part with $Q_2$ gives $0$, because $\pi$ is
stationary, and so $QF(x)=-1+\nu_x/\pi_x$ for $F(x)=\sum_y\pi_ym(x,y)$.  The
function $-\sum_z\nu_zG(\cdot,z)$ satisfies the same equation.  Its mean under
$\pi$ is $0$ and that of $F$ is $\Mbar$, so
\begin{equation}\label{eq:F}
 F(x)=\Mbar-\sum_z\nu_zG(x,z).
\end{equation}

For $f,h\colon V\times V\to\R$ let
$\cD_2(f,h)=-\sum_{x,y}\pi_x\pi_y\,f\,Q_{12}h$.  This form is symmetric, and
$\cD_2(f,f)\ge0$.  We know that
$Q_{12}w(x,y)=\one\{x=y\}(\nu_x/\pi_x^2-1/\pi_x)$.  Hence
\[
 \cD_2(f,w)=\sum_x(\pi_x-\nu_x)f(x,x)\quad\text{for all }f,\qquad\text{and}\qquad
 \cD_2(w,w)=\frac{\tau_0}2-\Mbar .
\]
Let $\gamma(z)=\sum_x\mu_xG(x,z)$ and $f(x,y)=\min(\gamma(x),\gamma(y))$.  Then
$f(x,x)=\gamma(x)$ and $\sum_x\pi_x\gamma(x)=0$, so by \eqref{eq:F}
\[
 \sum_x\mu_xF(x)=\Mbar-\sum_x\nu_x\gamma(x)=\Mbar+\cD_2(f,w)
 =\frac{\tau_0}2-\cD_2(w,w)+\cD_2(f,w)\le\frac{\tau_0}2+\frac14\,\cD_2(f,f).
\]

It remains to bound $\cD_2(f,f)$.  For a real number $c$ let
$\gamma_c=\min(\gamma,c)$.  The increments of $\gamma_c$ and of
$\gamma-\gamma_c=\max(\gamma-c,0)$ between two states never have opposite signs, so
$\cD(\gamma_c,\gamma-\gamma_c)\ge0$.  Since
$Q\gamma(x)=1-\mu_x/\pi_x$ and $\gamma_c\le c$,
\[
 \cD(\gamma_c,\gamma_c)\le\cD(\gamma_c,\gamma)
 =\sum_x(\mu_x-\pi_x)\gamma_c(x)\le c-\sum_x\pi_x\gamma_c(x).
\]
By symmetry
$\cD_2(f,f)=2\sum_y\pi_y\,\cD(\gamma_{\gamma(y)},\gamma_{\gamma(y)})$.  We use the last
bound with $c=\gamma(y)$ and take the mean over $y$.  Since
$\sum_y\pi_y\gamma(y)=0$,
\begin{equation}\label{eq:gini}
 \cD_2(f,f)\le-2\sum_{x,y}\pi_x\pi_y\min(\gamma(x),\gamma(y))
 =\sum_{x,y}\pi_x\pi_y\,|\gamma(x)-\gamma(y)| .
\end{equation}
The middle term is at most $2t$ if $\gamma\ge-t$.  This proves the general claim.
For $\mu=\delta_a$ we have $\gamma(x)=g(a)-\E_xH_a$ by \eqref{eq:G}, and
\eqref{eq:gini} gives the first inequality for $F(a)$.  Also
$\gamma(z)=g(z)-\E_aH_z\ge-\tau_0$: we have $\E_aH_z\le\E_aH_y+\E_yH_z$, and we
average over $y$ with law $\pi$.  Finally $\gamma$ has mean $0$, so it is
larger than $-\tau_0$ somewhere, and the middle term of \eqref{eq:gini} is less than
$2\tau_0$.
\end{proof}

\begin{proposition}\label{prop:any}
Two independent walks started from any two states meet in mean time at most
$\frac32\tau_0$.
\end{proposition}

If $V$ has two states and the walks start in different ones, this mean time is $\tau_0$, so
the best constant is at least $1$.  We know of no chain and no pair of states for which the mean meeting time is
larger than $\tau_0$.  The weaker bound $2\tau_0$ follows directly from
Proposition~\ref{prop:one}.  Start coalescing walks from $x$, from $y$ and
from a random state with law $\pi$.  Once the third walk has met both of the others, all
three are together, so the walks from $x$ and $y$ meet in mean time at most
$F(x)+F(y)<2\tau_0$.

\begin{proof}
Let $0<\lambda_1\le\dots\le\lambda_{n-1}$ be the nonzero eigenvalues of $-Q$.
Then $\tau_0=\sum_x\pi_xG(x,x)=\sum_j1/\lambda_j$.  For $x\in V$ and
$0\le k\le n-1$ let $\mu^x_k$ be the row with index $x$ of the matrix
\[
 \Bigl(I+\frac{Q}{\lambda_{k+1}}\Bigr)\Bigl(I+\frac{Q}{\lambda_{k+2}}\Bigr)
 \cdots\Bigl(I+\frac{Q}{\lambda_{n-1}}\Bigr).
\]
By a theorem of Micchelli and Willoughby \cite[Theorem~3.2]{MW} these matrices have
no negative entries.  The theorem is about symmetric matrices with nonnegative entries, and
one applies it to $cI+D^{1/2}QD^{-1/2}$, where $D$ is the diagonal matrix with the entries
$\pi_x$ and $c$ is large.  The version for reversible chains is \cite[Theorem~5.1]{AG}, with a
proof by probabilistic and combinatorial arguments.  The row sums are $1$ because $Q\one=0$.  So every $\mu^x_k$ is a
probability vector.  Clearly $\mu^x_{n-1}=\delta_x$.  The matrix for $k=0$ maps every
eigenfunction with a nonzero eigenvalue to $0$, so $\mu^x_0=\pi$.  By definition
\begin{equation}\label{eq:levels}
 \mu^x_kQ=\lambda_k(\mu^x_{k-1}-\mu^x_k),\qquad1\le k\le n-1 .
\end{equation}

Put $t_k=\sum_{j\le k}1/\lambda_j$ and $\gamma_k(z)=\sum_u\mu^x_k(u)G(u,z)$.
We apply \eqref{eq:levels} to $G(\cdot,z)$.  Since
$QG(\cdot,z)=1-\one_{\{z\}}/\pi_z$,
\[
 \gamma_{k-1}(z)-\gamma_k(z)=\frac1{\lambda_k}\Bigl(1-\frac{\mu^x_k(z)}{\pi_z}\Bigr)
 \le\frac1{\lambda_k} .
\]
As $\gamma_0=0$, we get $\gamma_k\ge-t_k$.

Now fix $x,y\in V$, let $m$ be the mean meeting time as before, and put
\[
 a_{k,l}=\sum_{u,v}\mu^x_k(u)\,\mu^y_l(v)\,m(u,v),\qquad\text{so that}\quad
 a_{n-1,n-1}=m(x,y).
\]
We show by induction on $k+l$ that $a_{k,l}\le\frac12(t_k+t_l+\tau_0)$.  If $l=0$, then
$a_{k,0}=\sum_u\mu^x_k(u)F(u)\le\frac12(\tau_0+t_k)$ by
Proposition~\ref{prop:one}, and the case $k=0$ is the same.  Let $k,l\ge1$.  We have
$Q_{12}m\ge-1$ everywhere, so \eqref{eq:levels} in both variables gives
\[
 \lambda_k(a_{k-1,l}-a_{k,l})+\lambda_l(a_{k,l-1}-a_{k,l})
 =\sum_{u,v}\mu^x_k(u)\,\mu^y_l(v)\,Q_{12}m(u,v)\ge-1 .
\]
By the induction hypothesis
\[
 (\lambda_k+\lambda_l)\,a_{k,l}\le1+\lambda_ka_{k-1,l}+\lambda_la_{k,l-1}
 \le1+\frac{\lambda_k+\lambda_l}2(t_k+t_l+\tau_0)-\frac12-\frac12 .
\]
This is the claim.  For $k=l=n-1$ it says that
$m(x,y)\le\frac12(\tau_0+\tau_0+\tau_0)$.
\end{proof}

The proof has an interpretation with strong stationary times.  Fill \cite{Fil09a,Fil09} used
the theorem of Micchelli and Willoughby to construct such times, and Jerison
\cite[Theorem~1.4]{Jer} used it to bound the separation from equilibrium for reversible chains
in discrete time with nonnegative eigenvalues.  By \eqref{eq:levels} one can give each walk a level, with the help of additional
randomness, so that the level goes down from $n-1$ to $0$ in steps of $1$ and stays at $k\ge1$
for an exponential time with rate $\lambda_k$, independently for different $k$, and so that at
every time the conditional law of the walk, given the levels up to this time, is $\mu^x_k$ if the
level is $k$.  So the walk is stationary when it has reached the level $0$.  We give the two walks independent levels, and the induction stops when the first of
them has reached the level $0$.

\section{Voter models on graphs}\label{sec:graphs}

Let $G$ be a connected simple graph with vertex set $V$, $|V|=N\ge2$, and
degrees $d_x$.  Let the steps of the voter model happen at the times of a
Poisson process with rate $N$.  Then every vertex acts at rate $1$, and we
have a voter model in continuous time with rates, for neighbors $x$ and $y$,
\[
 Q(x,y)=\frac1{d_x}\ \text{ (death--birth)},\qquad
 Q(x,y)=\frac1{d_y}\ \text{ (birth--death)}.
\]
The waiting times are independent of the types, so the mean number of steps to
consensus is $N\,\E C$.  Both generators are reversible.  For death--birth
updating $\pi_x=d_x/(2m)$, where $m$ is the number of edges, and
$c(x,y)=1/(2m)$.  For birth--death updating $\pi_x=1/(Sd_x)$ with
$S=\sum_v1/d_v\le N$, and $c(x,y)=1/(Sd_xd_y)$.  So
Lemma~\ref{lem:energy}(c) gives, for every path $v_0,\dots,v_\ell$,
\begin{equation}\label{eq:paths}
 R(v_0,v_\ell)\le2m\,\ell\ \text{ (death--birth)},\qquad
 R(v_0,v_\ell)\le S\sum_{i<\ell}d_{v_i}d_{v_{i+1}}\ \text{ (birth--death)}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:graphs}]
We use one fact several times.  In any graph the neighbors of a vertex that lie on a given shortest
path are among three consecutive vertices of that path, since otherwise there
would be a shorter path.

\emph{Death--birth.}  Let $D$ be the diameter of $G$ and take a shortest path
with $D$ edges.  It has no chords, and each of the $k=N-D-1$ other vertices
has at most three neighbors on it.  So
\[
 2m\le k(k-1)+6k+2D=(N-D)^2+3N-D-4 .
\]
By \eqref{eq:paths}, $\tcom\le2mD\le D(N-D)^2+3N^2\le\frac4{27}N^3+3N^2$, and
Theorem~\ref{thm:main} gives $\Tdb(G)=N\,\E C<\frac4{27}N^4+3N^3$.

\emph{Birth--death, all $N$.}  Let $v_0,\dots,v_\ell$ be a shortest path.
Every vertex has at most three neighbors on it, so $\sum_id_{v_i}\le3N$, as in
\cite[Section~6]{Sch2}.  For nonnegative numbers $a_i$,
\begin{equation}\label{eq:evenodd}
 \sum_ia_ia_{i+1}\le\Bigl(\sum_{i\text{ even}}a_i\Bigr)
 \Bigl(\sum_{i\text{ odd}}a_i\Bigr)\le\frac14\Bigl(\sum_ia_i\Bigr)^2 .
\end{equation}
Hence $R(v_0,v_\ell)\le S\cdot\frac94N^2$ by \eqref{eq:paths}, so
$\tcom\le\frac94N^3$ and $\Tbd(G)<\frac94N^4$.

\emph{Birth--death, large $N$.}  Write $r=R/S$.  By Lemma~\ref{lem:energy}(c)
this is a metric on $V$ with $r(x,y)\le d_xd_y$ for neighbors, and it is the
effective resistance if every edge $xy$ has resistance $d_xd_y$.  If $u$ and
$w$ have $k$ common neighbors $z$, then the paths $u,z,w$ share only their
ends and have resistance $d_z(d_u+d_w)\le N(d_u+d_w)$.  By the parallel law, and
since further edges can only lower a resistance,
\begin{equation}\label{eq:common}
 k\,r(u,w)\le N(d_u+d_w) .
\end{equation}

Put $t=N^{1/3}$.  Call two vertices \emph{linked} if they have at least $t$
common neighbors, and let $G'$ be the graph $G$ with an additional edge between
any two linked vertices that are not neighbors.  Let $x,y\in V$ and let
$P=v_0,\dots,v_\ell$ be a shortest path from $x$ to $y$ in $G'$.  The neighbors
in $G'$ of a vertex that lie on $P$ are among three consecutive vertices of $P$.
This holds all the more for its neighbors in $G$, so $\sum_id_{v_i}\le3N$.
Two vertices of $P$ that are not consecutive on it are never linked.  Call a
vertex of $P$ \emph{large} if its degree is at least $t^2$.  There are at most
$3N/t^2=3t$ large vertices.

A step of $P$ between linked vertices $u,w$ has length at most
$N(d_u+d_w)/t=t^2(d_u+d_w)$ by \eqref{eq:common}.  Every other step is an edge
$uw$ of $G$.  If one of its ends is not large, its length is at most
$d_ud_w\le t^2(d_u+d_w)$.  Together these steps have length at most
$t^2\cdot2\sum_id_{v_i}\le6t^2N=6t^5$.

The remaining steps join large vertices that are not linked.  Divide $P$ into
\emph{groups}, the maximal runs in which consecutive vertices are linked.  Let
$w_j$ be the largest degree of a large vertex in the $j$-th group, and $w_j=0$
if it has none.  A remaining step leads from one group to the next, so by
\eqref{eq:evenodd} these steps have length at most
$\sum_jw_jw_{j+1}\le\frac14(\sum_jw_j)^2$.  Choose a vertex $u_j$ of degree $w_j$
in every group with $w_j>0$.  Two chosen vertices are not linked: either they
are not consecutive on $P$, or they are consecutive but in different groups.  So
they have fewer than $t$ common neighbors, and none at all if they are more than
two steps apart on $P$.  Each chosen vertex has at most two later ones within
two steps.  Counting the union of the neighborhoods we get
$\sum_jw_j\le N+2\cdot3t\cdot t=t^3+6t^2$.  Altogether
\[
 r(x,y)\le6t^5+\tfrac14\bigl(t^3+6t^2\bigr)^2
 =\Bigl(\frac14+\frac9t+\frac9{t^2}\Bigr)N^2 .
\]
Since $S\le N$, Theorem~\ref{thm:main} gives the third bound.
\end{proof}

For the lower bound let $B$ be the barbell made of two cliques with $a\ge2$
vertices each and a path with $L\ge1$ edges, whose ends are one vertex of each
clique, the \emph{gates}.  It has $N=2a+L-1$ vertices.

\begin{proposition}\label{prop:barbell}
If $a$ and $L$ are $N/3+O(1)$, then $\Tdb(B)\ge\frac1{54}N^4-O(N^3)$.
\end{proposition}

\begin{proof}
Let $A$ and $A'$ be the vertex sets of the two cliques, and consider the walk
that jumps at rate $1$ to a random neighbor.  The number of edges is
$a(a-1)+L$, so $\pi(A)=\pi(A')=\frac12-O(1/N)$.

\emph{Hitting times.}  Let $uw$ be a bridge, that is, an edge whose removal
disconnects the graph, and let $e$ be the number of edges in the component of
$u$ after its removal.  Then $\E_uH_w=2e+1$.  (This is the mean return time
$2(e+1)$ to $w$ in the graph that consists of that component and the edge,
minus $1$.)  So every step along the path away from a clique costs at least
$a(a-1)$ on average.  Let $z$ be on the path at distance $\ell$ from the gate
of $A$, and let $x\in A$, $y\in A'$.  Then $\E_xH_z\ge\ell a(a-1)$ and
$\E_yH_z\ge(L-\ell)a(a-1)$.  If $z\in A$, then $\E_yH_z\ge La(a-1)$, because
the walk must reach the gate of $A$ first; similarly for $z\in A'$.  In all
cases $\E_xH_z+\E_yH_z\ge La(a-1)$.  Averaging over $x$ and $y$ we get
$\E_\pi H_z\ge\pi(A)La(a-1)$ for every vertex $z$, and
Proposition~\ref{prop:pair} gives
\[
 \Mbar=\frac12\sum_z\nu_z\E_\pi H_z\ge\frac12\pi(A)La(a-1)
 \ge\frac14La^2-O(N^2).
\]

\emph{Two walks in the same clique.}  Let $m(x,y)$ be the mean meeting time
and $m^*=\max m$.  Then $m^*\le\E C=O(N^3)$ by Theorem~\ref{thm:graphs}.  Let
$x,y\in A$ and run the walks until they meet or one of them leaves $A$.  Until
then each jump leads to a meeting with probability at least $1/a$.  So there
are at most $a$ jumps in the mean, taking mean time at most $a/2$.  A jump
ends at the gate with probability at most $1/(a-1)$, so at most
$1+a/(a-1)\le3$ jumps in the mean start at the gate, where the $1$ stands for a
walk that is there at time $0$, and each of these jumps leaves $A$ with
probability $1/a$.  Hence $m(x,y)\le a/2+3m^*/a=O(N^2)$.

\emph{Conclusion.}  The two stationary walks start in the same clique with
probability $\frac12-O(1/N)$, so $\Mbar\le(\frac12+O(1/N))m^*+O(N^2)$.  This
gives $\E C\ge m^*\ge2\Mbar-O(N^2)\ge\frac12La^2-O(N^2)$, and
$\Tdb(B)=N\,\E C\ge\frac1{54}N^4-O(N^3)$.
\end{proof}

\section{Kemeny's constant}\label{sec:kemeny}

In this section $Q$ is reversible.  We scale time so that $\tau_0=1$.  Write
$\ang f=\sum_x\pi_xf(x)$ and $\cD(f)=\cD(f,f)=-\ang{fQf}$.  With $G$ and
$g(x)=G(x,x)=\E_\pi H_x$ as in Section~\ref{sec:two} put
\[
 h(x)=1+g(x)\ge1,\qquad\text{so that }\ang g=1,\ \ang h=2 .
\]

\subsection{Moving targets and killed walks}

\begin{lemma}\label{lem:point}
For all $f\colon V\to\R$ and $x\in V$ we have
$|f(x)-\ang f|^2\le g(x)\cD(f)$ and $\ang{f^2}-\ang f^2\le\cD(f)$.  If
$f(x)=0$, then $\ang{f^2}\le h(x)\cD(f)$.
\end{lemma}

\begin{proof}
Let $\lambda_i>0$ be the nonzero eigenvalues of $-Q$ and $\phi_i$ the
eigenfunctions, orthonormal in $L^2(\pi)$.  Then
$G(x,x)=\sum_i\phi_i(x)^2/\lambda_i$, and the first bound is the
Cauchy--Schwarz inequality.  Taking means, $\sum_i1/\lambda_i=\tau_0=1$, so
every $\lambda_i$ is at least $1$; this is the second bound.  If $f(x)=0$,
then $\ang f^2\le g(x)\cD(f)$ by the first, and the third follows.
\end{proof}

\begin{lemma}\label{lem:moving}
Let $X$ be a walk started from $\pi$ and let $z\colon[0,T]\to V$ be piecewise
constant.  Then
$\P(X_t\ne z(t)\text{ for all }t\in[0,T])\le\exp\bigl(-\int_0^T\frac{dt}{h(z(t))}\bigr)$.
\end{lemma}

\begin{proof}
For $x\in V$ and $s\ge0$ let $K_s^xf(y)=\E_y[f(X_s)\one\{H_x>s\}]$.  This
function vanishes at $x$, and it does not depend on the value $f(x)$.  On the
functions that vanish at $x$ the operators $K_s^x$ form the semigroup of the walk
killed at $x$.  So by Lemma~\ref{lem:point} the norm of $K_s^x$ in $L^2(\pi)$ is
at most $e^{-s/h(x)}$.  If $z$ is equal to $x_1,\dots,x_k$ on consecutive
intervals of lengths $s_1,\dots,s_k$, then the probability in question is
$\ang{K_{s_1}^{x_1}\cdots K_{s_k}^{x_k}1}$, because almost surely $X$ does not
jump at an end of one of these intervals.
\end{proof}

This is the method of Oliveira \cite[Section~5]{Oli12}, who bounded the
probability by means of $\thit$.  For $b>0$ let $D_b=-Q+b/h$, where $b/h$
acts by multiplication.  By the Feynman--Kac formula
\begin{equation}\label{eq:FK}
 e^{-tD_b}f(x)=\E_x\Bigl[f(X_t)\exp\Bigl(-b\int_0^t\frac{ds}{h(X_s)}\Bigr)\Bigr],
\end{equation}
so $e^{-tD_b}$ and $\Gamma_b=D_b^{-1}=\int_0^\infty e^{-tD_b}dt$ preserve
nonnegative functions.  Let $\Gamma_b(x,y)$ be the kernel of $\Gamma_b$ with
respect to $\pi$, that is $\Gamma_bf(x)=\sum_y\pi_y\Gamma_b(x,y)f(y)$.  It is
symmetric.

\begin{lemma}\label{lem:killed}
$0\le\Gamma_b(x,y)\le\min(h(x),h(y))-1+\frac2b$.  In particular
$v:=\Gamma_11$ satisfies $1\le v\le3$.
\end{lemma}

\begin{proof}
Since $\ang f^2\le\ang h\ang{f^2/h}=2\ang{f^2/h}$, Lemma~\ref{lem:point} and
the Cauchy--Schwarz inequality give
\[
 |f(x)|\le\sqrt{g(x)\cD(f)}+\sqrt{\tfrac2b\cdot b\ang{f^2/h}}
 \le\sqrt{\bigl(h(x)-1+\tfrac2b\bigr)\ang{f\,D_bf}} .
\]
For $f=\Gamma_b(\cdot,x)$ we have $\ang{f\,D_bf}=f(x)=\Gamma_b(x,x)$.  So
$\Gamma_b(x,x)\le h(x)-1+\frac2b$.  By the strong Markov property
$\Gamma_b(x,y)=\E_x[\exp(-b\int_0^{H_y}ds/h(X_s))]\,\Gamma_b(y,y)
\le\Gamma_b(y,y)$, and by symmetry $\Gamma_b(x,y)\le\Gamma_b(x,x)$.  Finally
$v\le\ang{1+h}=3$, and $D_11=1/h\le1$ gives $1=\Gamma_1D_11\le v$.
\end{proof}

\subsection{The schedule}

Now we prove Theorem~\ref{thm:kemeny}.  We follow the strategy of Oliveira
\cite{Oli12}: independent stationary walks in groups, where during the $j$th
time interval only group $j$ may stop others.  The new ingredient is a
schedule adapted to the distribution of $h$.

Let $r=\frac75$.  For $i,j\ge0$ put $B_i=\{x:2^i\le h(x)<2^{i+1}\}$,
$V_j=\{x:h(x)\ge2^j\}$ and
\[
 w_i=\tfrac12\ang{h\one_{B_i}},\qquad d_j=\sum_{i\ge0}w_ir^{-|i-j|}.
\]
Since $\ang h=2$, we have $\sum_iw_i=1$, and therefore
\begin{equation}\label{eq:d}
 w_j\le d_j\le1,\qquad \tfrac1r\le\tfrac{d_{j+1}}{d_j}\le r,\qquad
 \sum_{j\ge0}d_j\le\sum_{k\in\mathbb Z}r^{-|k|}=\tfrac{r+1}{r-1}=6 .
\end{equation}
The numbers $d_j$ control how much mass lies at large values of $h$:
\begin{equation}\label{eq:mass}
 2^j\pi(V_j)\le2d_j,\qquad
 2^j\sum_{x,y\in V_j}\pi_x\pi_y\min\bigl(h(x),h(y)\bigr)\le4d_j^2 .
\end{equation}
For the proof let $x\in B_{j+k}$ and $y\in B_{j+l}$ with $0\le k\le l$; pairs with
$k>l$ follow by symmetry.  Then
$2^j\le2^{j+k}r^{-k}\le h(x)r^{-k}$.  The sum of $\pi_xh(x)r^{-k}$ over
$x\in V_j$, where $k=k(x)$, is $2\sum_{k\ge0}w_{j+k}r^{-k}\le2d_j$, and this gives
the first bound.  Since $r^2<2$, also $2^j\le2^{j+l}r^{-2l}\le h(y)r^{-k-l}$, and
$\min(h(x),h(y))\le h(x)$.  So
$2^j\min(h(x),h(y))\le h(x)r^{-k}\cdot h(y)r^{-l}$, which gives the second.  For
$j=0$ the first bound says $d_0\ge\frac12$.

Now let
\[
 b_0=1,\quad T_0=30,\qquad
 b_j=\Bigl\lceil\frac{4\cdot2^j}{d_j}\Bigr\rceil,\quad
 T_j=\tfrac{29}{10}\,d_j\quad(j\ge1),\qquad \eps=\frac1{7300}.
\]
By \eqref{eq:d}, $2^j/d_j$ is at least $1$ and increases with $j$.  So $b_j$ is
nondecreasing, $b_j\ge8$ for $j\ge1$, and
\begin{equation}\label{eq:b}
 b_{j+1}\le\frac{8\cdot2^j}{d_{j+1}}+1\le\bigl(8r+1\bigr)\frac{2^j}{d_j}
 =\frac{61}5\cdot\frac{2^j}{d_j},\qquad
 \sum_{j\ge0}T_j\le30+\tfrac{29}{10}\bigl(6-\tfrac12\bigr)<46 .
\end{equation}
Define $u_{-1}=1$ and $u_j=e^{-T_jD_{b_j}}u_{j-1}$ for $j\ge0$, and put
$S_j=\ang{u_j}$, so that $S_{-1}=1$.

\begin{lemma}\label{lem:mono}
For $j\ge0$ we have $0\le u_j\le u_{j-1}$ and $T_jb_j\ang{u_j/h}\le S_{j-1}$.
\end{lemma}

\begin{proof}
Let $u(s)$ run through the intervals $0,1,\dots,j$, with $-u'=D_{b_i}u$ in
interval $i$.  Then $u\ge0$.  We claim that $-u'\ge0$.  At the start
$D_{b_0}1=b_0/h\ge0$.  Within interval $i$ the function $D_{b_i}u$ evolves by the
positive semigroup $e^{-sD_{b_i}}$, and at the start of interval $i\ge1$ it changes
by $(b_i-b_{i-1})u/h\ge0$.  So $u$ is nonincreasing in $s$, and in interval $j$ it is
at least $u_j$.  Integrate $-\ang{u'}=b_j\ang{u/h}$ over this interval.
\end{proof}

\begin{proposition}\label{prop:induct}
$S_j\le\frac{34}5\,\eps\,2^{-j}d_j^2$ for every $j\ge0$.
\end{proposition}

\begin{proof}
First, $D_1v=1\ge v/3$, so $e^{t/3}e^{-tD_1}v$ is nonincreasing in $t$, and
\begin{equation}\label{eq:u0}
 u_0=e^{-30D_1}1\le e^{-30D_1}v\le e^{-10}v\le3e^{-10}<\eps .
\end{equation}
Since $d_0\ge\frac12$, this gives $S_0\le\eps\le4\eps d_0^2$, which is the claim for
$j=0$.

For $j\ge1$ let $E_j=\Gamma_2\one_{V_j}$.  By Lemma~\ref{lem:killed} the kernel
$\Gamma_2(x,y)$ is at most $\min(h(x),h(y))$.  We show by induction that
\begin{equation}\label{eq:point}
 u_j\le\eps\bigl(\tfrac14d_j+E_j\bigr)\qquad(j\ge1).
\end{equation}
At the start of interval $j$ we have
\begin{equation}\label{eq:start}
 u_{j-1}\le\eps\bigl(\tfrac{63}{20}d_j+E_j\bigr).
\end{equation}
For $j=1$ this holds because $u_0\le\eps$ and
$\frac{63}{20}d_1\ge\frac{63}{20}\cdot\frac{d_0}r\ge\frac98$.  For $j\ge2$ the set
$V_{j-1}$ is the union of $V_j$ and $B_{j-1}$, and
$\Gamma_2\one_{B_{j-1}}\le\ang{h\one_{B_{j-1}}}=2w_{j-1}\le2d_{j-1}$.  So
\eqref{eq:point} for $j-1$ gives
$u_{j-1}\le\eps(\frac94d_{j-1}+E_j)$, and $\frac94d_{j-1}\le\frac94r\,d_j$.

During interval $j$ we compare with
$q(t)=\eps\bigl(\alpha(t)+E_j\bigr)$, where $\alpha(t)=\frac{63}{20}d_j-t$ and
$0\le t\le T_j$.  Then $\alpha(t)\ge\alpha(T_j)=\frac14d_j$.  Write $b=b_j$.  Since
$D_b=D_2+(b-2)/h$ and $D_2E_j=\one_{V_j}$,
\[
 D_b\bigl(\alpha+E_j\bigr)=\frac{b\alpha}h+\one_{V_j}+\frac{(b-2)E_j}h\ge1 .
\]
Indeed, the second term is $1$ on $V_j$, and elsewhere $h<2^j\le\frac14b_jd_j\le b\alpha$.
Therefore $q'+D_bq\ge-\eps+\eps=0$.  By \eqref{eq:start} the function $q-e^{-tD_b}u_{j-1}$ is
nonnegative at $t=0$, and since $e^{-tD_b}$ preserves nonnegative functions, it
remains so up to $t=T_j$.  This is \eqref{eq:point}.

Now we take means.  By \eqref{eq:point} and \eqref{eq:mass},
\[
 2^j\ang{u_j\one_{V_j}}\le\eps\Bigl(\tfrac14d_j\cdot2^j\pi(V_j)+
 2^j\!\!\sum_{x,y\in V_j}\!\pi_x\pi_y\min\bigl(h(x),h(y)\bigr)\Bigr)
 \le\eps\bigl(\tfrac12+4\bigr)d_j^2 .
\]
Outside $V_j$ we have $1\le2^j/h$, and $T_jb_j\ge\frac{58}5\,2^j$.  So by
Lemma~\ref{lem:mono} and the claim for $j-1$,
\[
 2^j\ang{u_j(1-\one_{V_j})}\le4^j\ang{u_j/h}\le\tfrac5{58}\,2^jS_{j-1}
 \le\tfrac5{58}\cdot2\cdot\tfrac{34}5\,\eps\,d_{j-1}^2
 \le\tfrac{34}{29}\,r^2\eps\,d_j^2 .
\]
Add the two bounds: $\frac92+\frac{34}{29}\cdot\frac{49}{25}<\frac{34}5$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kemeny}]
Let $J\ge0$.  Take independent walks started from $\pi$, in groups
$0,1,\dots,J+1$, with $b_j$ walks in group $j$.  Divide a time interval into
consecutive intervals $J,J-1,\dots,0$, in this order, where interval $j$ has
length $T_j$.  During interval $j$ every living walk of a group $i>j$ dies when
it is in the same state as a walk of group $j$.  The walks of group $j$ are all
alive during interval $j$, because they can die only later.  Group $0$ has one
walk, and it does not die.

Consider a walk of group $j+1$.  Given its path $z$, it survives only if all
walks of the groups $j,j-1,\dots,0$ avoid $z$, each during its own interval.
These walks are independent of $z$ and of each other, and stationary.  By
Lemma~\ref{lem:moving} the conditional probability is at most
$\exp(-\sum_{i\le j}b_i\int_{(i)}dt/h(z(t)))$, where $(i)$ is interval $i$.  By
\eqref{eq:FK} the mean of this over $z$ is $\ang{u_j}=S_j$.  By
\eqref{eq:b}, Proposition~\ref{prop:induct} and \eqref{eq:d}, the mean
number of walks outside group $0$ that are alive at the end is at most
\[
 \sum_{j=0}^Jb_{j+1}S_j\le\sum_{j\ge0}\frac{61}5\cdot\frac{2^j}{d_j}\cdot
 \frac{34}5\,\eps\,2^{-j}d_j^2=\frac{2074}{25}\,\eps\sum_{j\ge0}d_j
 \le\frac{6\cdot2074}{25\cdot7300}<\frac7{100}.
\]

We compare this with coalescing walks \cite[Proposition~3.2]{Oli12}.  Let
$F_0$ be the set of initial states of all our walks.  Then coalescing walks
from $F_0$ can be constructed so that at every time each of their states holds
a living walk.  For each occupied state choose a living walk there as its
representative and let it move with its representative.  If two
representatives come to the same state, the two coalescing walks merge and we
keep one representative.  If a representative dies, there is a living walk at
the same state, and we choose it instead.  All choices depend on the past only,
so as long as the representatives are in different states, their joint jump rates
are those of independent walks with generator $Q$, as they should be.

Hence coalescing walks from $F_0$ are still more than one after time
$\sum_{j\le J}T_j\le46$ with probability at most $\frac7{100}$.  Given
$F_0=V$ they are the coalescing walks of the introduction, so
$\P(F_0=V)\,\P(C>46)\le\frac7{100}$.  As $J\to\infty$ the number of walks
tends to infinity and $\P(F_0=V)\to1$.  Hence $\P(C>46)\le\frac7{100}$.  If we
start coalescing walks from a subset of $V$ only, the time until they have merged can
only become smaller.  So we can restart at the times $46,92,\dots$ and get
$\P(C>46k)\le(\frac7{100})^k$ and
\[
 \E C\le\frac{46}{1-7/100}=\frac{4600}{93}<50 .
\]
Undoing the scaling gives $\E C\le50\,\tau_0$.
\end{proof}

\section{How sharp is Theorem~\ref{thm:main}?}\label{sec:sharp}

Throughout this section $Q$ is reversible.  For the complete graph
$\E C/\tcom=\frac12(1-\frac1n)$, so the constant $1$ in front of $\tcom$ cannot be
replaced by a number below $\frac12$.

\begin{question}\label{q:half}
Is $\E C\le\frac12(1-\frac1n)\tcom$ for every irreducible reversible chain with $n$
states?  Is at least $\E C\le\frac12\tcom$, and hence $\E C\le\thit$?
\end{question}

An even stronger inequality suggests itself.  By \eqref{eq:pairR} the mean
meeting time of two stationary walks is at most
$\frac14(1-\sum_x\pi_x^2)\tcom$.  On the complete graph $\E C$ is exactly twice
that meeting time, and under the mixing conditions of \cite{Oli13} it is close to
twice that time.  This suggests
\begin{equation}\label{eq:M}
 \E C\;\le\;\frac12\Bigl(1-\sum_x\pi_x^2\Bigr)\,\tcom .
\end{equation}
There is equality for every chain with two states, where both sides are
$\pi_1\pi_2/c(1,2)$, and also if $\pi$ is uniform and all conductances $c(x,y)$,
$x\ne y$, are equal to $c$, where $k$ walks merge at rate $nk(k-1)c$ and both sides
are $(1-\frac1n)/(nc)$.  We checked \eqref{eq:M} on all $995$ connected graphs with
$2\le N\le7$ vertices, up to isomorphism, for both updating rules of
Section~\ref{sec:graphs}.  It holds, and there is
equality only for the complete graphs.  We can prove it in two cases.
Nevertheless it is false in general.  The programs for the computations in this section
accompany the paper.

\begin{proposition}\label{prop:three}
Inequality \eqref{eq:M} holds for $n\le3$.  For $n=3$ there is equality only if
$\pi$ is uniform and the three conductances are equal.
\end{proposition}

\begin{proof}
Let $n=3$, let $\pi$ be proportional to $(p,q,r)$, $W=p+q+r$, and scale time so
that $Q(i,j)=c_{ij}/m_i$ with $(m_1,m_2,m_3)=(p,q,r)$, which means
$c_{ij}=W\,c(i,j)$.  Write
$\alpha=c_{12}$, $\beta=c_{13}$, $\gamma=c_{23}$ and let $\alpha$ be the
smallest of them.  With $D=\alpha\beta+\alpha\gamma+\beta\gamma$ the series and
parallel laws give $\tcom=W(\beta+\gamma)/D$.  With $K=pq+pr+qr$ the right side
of \eqref{eq:M} is $K(\beta+\gamma)/(WD)$.

From three walks every jump leads to a meeting, so the first meeting happens
after mean time $pqr/Z$ with
$Z=(\alpha+\beta)qr+(\alpha+\gamma)pr+(\beta+\gamma)pq$.  At that time one of
the three pairs has met, and the other two pairs meet at time $C$.  Hence
$2\,\E C=m_{12}+m_{13}+m_{23}-pqr/Z$, where $m_{ij}$ are the mean meeting times
of pairs.  These solve
\[
\begin{pmatrix}
(\alpha+\beta)q+(\alpha+\gamma)p&-\gamma p&-\beta q\\
-\gamma p&(\alpha+\beta)r+(\beta+\gamma)p&-\alpha r\\
-\beta q&-\alpha r&(\alpha+\gamma)r+(\beta+\gamma)q
\end{pmatrix}
\begin{pmatrix}m_{12}\\m_{13}\\m_{23}\end{pmatrix}
=\begin{pmatrix}pq\\pr\\qr\end{pmatrix}.
\]
The matrix is positive definite, since it belongs to the Dirichlet form of the pair
of walks killed when they meet.  Let $\Delta>0$ be its determinant and $J/\Delta$ the
sum of the solution.  Then
the right side of \eqref{eq:M} minus $\E C$ equals
\[
 \frac{2K(\beta+\gamma)Z\Delta+WD\,(pqr\Delta-ZJ)}{2WDZ\Delta}.
\]
Put $\beta=\alpha+s$ and $\gamma=\alpha+t$ with $s,t\ge0$, and write the masses
in increasing order as $x$, $x+y$, $x+y+z$ with $x>0$ and $y,z\ge0$.  For each of
the six orders the numerator is a polynomial in $x,y,z,\alpha,s,t$ with at most
$502$ monomials, and a computer algebra calculation shows that all its
coefficients are positive.  Among its terms are $40x^5\alpha^5(y^2+z^2)$,
$600x^7\alpha^4(s+t)$ and $84x^7s^3t^2$.  If $\alpha>0$, equality therefore
forces $y=z=s=t=0$.  If $\alpha=0$, then $s,t>0$ because the chain is
irreducible, and the inequality is strict.
\end{proof}

\begin{proposition}\label{prop:equal}
Inequality \eqref{eq:M} holds if $c(x,y)$ is the same for all $x\ne y$, for every
$n$ and every $\pi$.
\end{proposition}

\begin{proof}
Scale time so that $c(x,y)=1$, that is $Q(i,j)=1/\pi_i$ for $i\ne j$.  Then
$\tcom=2/n$, and we must show $n\,\E C\le1-\sum_i\pi_i^2$.

\emph{The last state.}  Let $S$ be the set of occupied states, $k=|S|$,
$\Sigma(S)=\sum_{i\in S}1/\pi_i$ and $f(S)=\frac1k\sum_{i\in S}\pi_i$.  A walk at
$i$ jumps to every other state at rate $1/\pi_i$.  Adding up the changes of $f$,
over the unoccupied and the occupied targets, one finds that for $k\ge2$ the
generator maps $f$ to $\Sigma(S)/k-n$.  With $k$ walks the merging rate is
$(k-1)\Sigma(S)$, and one merger ends this phase, so the integral of
$\Sigma(S)/k$ over the phase has mean $\frac1{k(k-1)}$.  Let $I$ be the state
in which the last two walks merge and $\mu_i=\P(I=i)$.  By Dynkin's formula
\[
 \sum_i\mu_i\pi_i-\frac1n=\sum_{k=2}^n\frac1{k(k-1)}-n\,\E C,
 \qquad\text{so}\qquad n\,\E C=1-\sum_i\mu_i\pi_i .
\]
It remains to prove $\sum_i\mu_i\pi_i\ge\sum_i\pi_i^2$.  Since
$\sum_i\pi_i(\mu_i/\pi_i)=1$, this says that $\mu_i/\pi_i$ and $\pi_i$ are
nonnegatively correlated under $\pi$.  We show that $\mu_i/\pi_i$ is a
nondecreasing function of $\pi_i$.

\emph{Occupation times.}  For $|S|=k\ge2$ let $z(S)$ be the mean time during which
$S$ is the set of occupied states, divided by $\prod_{i\in S}\pi_i$.  For
$i\in S$ and a function $f$ of $k$-sets put
\[
 A_if(S)=n f(S)-\sum_{a\notin S\setminus i}f(S\setminus i\cup a),
\]
where $S\setminus i\cup a$ stands for $(S\setminus\{i\})\cup\{a\}$, and $a=i$ is
allowed.  Similarly $S\cup j$ stands for $S\cup\{j\}$.  Balancing the mean numbers of arrivals and departures at
$S$ gives
\begin{equation}\label{eq:occ}
 \sum_{i\in S}\frac{A_iz(S)}{\pi_i}=w(S),\qquad
 w(S)=k\sum_{j\notin S}z(S\cup j)\ \ (k<n),\qquad
 w(V)=\prod_i\pi_i^{-1}.
\end{equation}
Functions of a $k$-set with a marked element $l$ are treated in the same way: if
$A_i$ replaces $i\ne l$, the mark stays, and if $i=l$ is replaced, the new element
is marked.  For $i\ne l$ in $S$ we have
\begin{equation}\label{eq:comm}
 (A_i+1)A_lz=(A_l+1)A_iz,\qquad
 (A_i+1)w(S)=k\sum_{j\notin S}A_iz(S\cup j)\quad(k<n).
\end{equation}
For the first identity let $i$ and $l$ be replaced by $a$ and $b$, where $(a,b)$ is an
ordered pair of distinct elements outside $S\setminus\{i,l\}$.  The double sum in
$A_iA_lz$ runs over the pairs with $a\ne l$, and the one in $A_lA_iz$ over those with
$b\ne i$.  So their difference is the sum over all pairs with $b=i$ minus the sum over
all pairs with $a=l$, and these are the sums in $A_lz$ and in $A_iz$.  For the second
identity consider the pairs $(a,j)$ in the same way; those with $j=i$ add up to
$w(S)/k$.

\emph{$A_iz(S)>0$ for all $i\in S$.}  For $k=n$ we have $A_iz(V)=(n-1)z(V)>0$.
Let $k<n$, suppose the claim holds for $k+1$, and let $(S,i)$ minimize
$\varrho_i(S)=A_iz(S)/\pi_i$ among the marked $k$-sets.  Apply $A_i+1$ to
\eqref{eq:occ} and use \eqref{eq:comm}:
\[
 (A_i+1)w(S)=\Bigl[(n+1)\varrho_i(S)-\sum_{a\notin S\setminus i}
 \varrho_a(S\setminus i\cup a)\Bigr]
 +\sum_{l\in S\setminus i}\frac{\pi_i}{\pi_l}\Bigl[(n+1)\varrho_i(S)
 -\sum_{a\notin S\setminus l}\varrho_i(S\setminus l\cup a)\Bigr].
\]
Each sum over $a$ has $n-k+1$ terms, so each bracket is at most
$k\varrho_i(S)$.  By \eqref{eq:comm} and the induction hypothesis the left side
is positive.  So $\varrho_i(S)>0$.

\emph{Monotonicity.}  Let $\pi_i\ge\pi_j$.  We claim $z(E\cup i)\ge z(E\cup j)$ for
every set $E$ with $k-1$ elements that contains neither $i$ nor $j$.  For $k=n$
there is no such $E$.  Let $k<n$ and suppose the claim holds for $k+1$.  Then
$w(E\cup i)\ge w(E\cup j)$, because the term $z(E\cup i\cup j)$ appears on both
sides.  Let $E$ minimize $\Delta(E)=z(E\cup i)-z(E\cup j)$ and subtract the
equations \eqref{eq:occ} for $E\cup i$ and $E\cup j$.  The marks $i$ and $j$
contribute
\[
 \frac{n\Delta(E)}{\pi_i}+\Bigl(\frac1{\pi_i}-\frac1{\pi_j}\Bigr)A_jz(E\cup j)
 \le\frac{n\Delta(E)}{\pi_i},
\]
and a mark $l\in E$ contributes
$\pi_l^{-1}\bigl[n\Delta(E)-\sum_a\Delta(E\setminus l\cup a)\bigr]$.  Here $a$ runs
through the $n-k$ elements outside $E\setminus l$ other than $i$ and $j$, because the
terms with $a=j$ for $E\cup i$ and with $a=i$ for $E\cup j$ are equal and cancel.  So
the contribution of $l$ is at most $k\Delta(E)/\pi_l$.  If $\Delta(E)<0$, the total
is negative, a contradiction.

Finally the last merger happens at $i$ from $\{i,j\}$ at rate $1/\pi_j$, so
$\mu_i/\pi_i=\sum_{j\ne i}z(\{i,j\})$.  By the claim for $k=2$ this is a
nondecreasing function of $\pi_i$.
\end{proof}

\begin{proposition}\label{prop:false}
Inequality \eqref{eq:M} fails for the following chain with $40$ states.  There are
$28$ states of mass $\frac1{1228}$ and $12$ states of mass $\frac{100}{1228}$.
The conductances are $15$ between two light states, $23$ between two heavy states
and $5$ between a light and a heavy state.
\end{proposition}

\begin{proof}
The Laplacian $L$ acts on vectors that are supported on the light states and add
up to $0$ as multiplication by $28\cdot15+12\cdot5=480$, and on such vectors on
the heavy states by $12\cdot23+28\cdot5=416$.  So $R=\frac2{480}$ for two light
states and $R=\frac2{416}$ for two heavy states, and for a light and a heavy state
$R=\frac{27/28}{480}+\frac{11/12}{416}+\frac1{28\cdot12\cdot5}=\frac1{208}$.
Thus $\tcom=\frac1{208}$, and the right side of \eqref{eq:M} is
$\frac{346989}{156830336}\approx0.0022125120$.  By symmetry the numbers of occupied
light and heavy states form a Markov chain, and $\E C$ is the solution of a linear
system with rational coefficients.  Solving it exactly gives a rational number,
$\E C\approx0.0022126771$.
\end{proof}

The left side of \eqref{eq:M} is larger by a factor of about $1+7.46\cdot10^{-5}$
here.  The
smallest example that we know has $17$ states: $6$ of mass $\frac1{11006}$ and $11$ of
mass $\frac{1000}{11006}$, with conductances $20$, $9$ and $4$ in the same roles.  There
the factor is about $1+1.19\cdot10^{-7}$.  In all examples that we have
computed $\E C\le\frac12(1-\frac1n)\tcom$, so Question~\ref{q:half} remains open.  The
bound $\E C\le\frac12\tcom$ would improve the constants in Theorem~\ref{thm:graphs} for
large $N$ by a factor $2$.

One might also hope for $\E C\le\tau_0$, in the spirit of
Theorem~\ref{thm:kemeny}.  This fails already for three states.  For
$\pi=(\frac14,\frac14,\frac12)$ and conductances
$(c_{12},c_{13},c_{23})=(2,1,1)$ one finds $\E C=\frac{27}{154}$ and
$\tau_0=\frac7{40}<\frac{27}{154}$.

\section{The double star under death--birth updating}\label{sec:double}

Brewster et al.\ \cite{BSR} left the double star under death--birth updating as an
open entry in their table.  Oliveira's theorem gives $O(N^2)$, and Schubr
\cite[Theorem~1.1]{Sch2} proved that $\Tdb=\frac12N^2+O(N\log N)$ if both hubs have
equally many leaves; the constant $\frac12$ goes back to the meeting time of two
walks found by Iwamasa and Masuda \cite{IM14}.  Here we find the limit law, for
stars of any relative sizes joined along any fixed graph.

Let $H$ be a connected simple graph with vertices $1,\dots,r$, $r\ge2$, and let
$\alpha_1,\dots,\alpha_r>0$.  Let $G_n$ be the graph that arises from $H$ when
$n_i=\lfloor\alpha_in\rfloor$ leaves are attached to each vertex $i$, which we now
call a \emph{hub}, and let $N_n=r+\sum_in_i$.  Let $\cT_n$ be the number of steps
to consensus on $G_n$ under death--birth updating, started with all types
different.  Let $C_H$ be the coalescence time on $H$ for walks that jump from $i$
along each edge at $i$ at rate $1/\alpha_i$.

\begin{theorem}\label{thm:double}
As $n\to\infty$, $\cT_n/(2nN_n)$ converges to $C_H$ in distribution, and its mean
converges to $\E C_H$.
\end{theorem}

For the double star, $r=2$ and $\alpha_1=\alpha_2=1$, the time $C_H$ is exponential
with rate $2$ and $2nN_n\sim N_n^2$.  So $\cT_n/N_n^2$ converges to an exponential
variable with mean $\frac12$.  If the two stars have sizes in the ratio
$\alpha_1:\alpha_2$, the limit of $\E\cT_n/N_n^2$ is
$2\alpha_1\alpha_2/(\alpha_1+\alpha_2)^2$.  For $r$ equal stars whose hubs form a
complete graph it is $\frac2r(1-\frac1r)$.

\begin{proof}
Let $C_n$ be the coalescence time of walks on $G_n$ that jump at rate $1$ to a
random neighbor, and let $\delta_i$ be the degree of $i$ in $H$.  We construct the
walks from independent Poisson processes of arrows: at rate $1$ an arrow points from
a vertex to a random neighbor, and all walks at that vertex follow it.

\emph{Within a star.}  Suppose first that the arrows between hubs are removed, and
consider two walks in the same star $i$.  They leave its hub at rate
$q=n_i/(n_i+\delta_i)\le1$.  Let $a$ and $b$ be the largest mean times until they
meet if they start at two leaves, and at the hub and a leaf.  Then
$a\le\frac12+b$ and $(1+q)b\le1+qa$, so $b\le1+\frac q2$ and $a\le2$.  Hence they
have not met by time $4k$ with probability at most $2^{-k}$.  Compare every walk with
one fixed walk of the same star: at time $\sqrt n$ every star that contained walks at
time $0$ contains exactly one, up to probability $O(N_n2^{-\sqrt n/4})$.

Now put back the arrows between hubs.  Their total rate is
$\sum_i\delta_i/(n_i+\delta_i)=O(1/n)$.  Call a time window of length $\sqrt n$
\emph{good} if no arrow between hubs occurs in it and if at its end every occupied
star contains exactly one walk.  The set of occupied stars is then the same at both
ends of the window.  Given the past, a window that starts at a stopping time is good
with probability $1-O(n^{-1/2})$, uniformly in the positions of the walks.

\emph{Between stars.}  A single walk at hub $i$ moves to another hub with probability
$p_i=\delta_i/(n_i+\delta_i)$, and otherwise it is back at $i$ after mean time $2$.
So the number of its visits to $i$ until it leaves the star, the last one included,
is geometric with mean $1/p_i$.  Since $np_i\to\delta_i/\alpha_i$, the time until it
leaves, divided by $2n$, converges to an exponential variable with rate
$\delta_i/\alpha_i$, uniformly in the starting point in the star.  The hub that it
moves to is uniform among the $\delta_i$ neighbors of $i$ in $H$ and independent of
that time.

\emph{The limit.}  Let $\rho_0=0$ and $\sigma_k=\rho_k+\sqrt n$, where $\rho_{k+1}$ is
the first time after $\sigma_k$ at which a walk moves between hubs; we stop at the
first $\sigma_k$ at which only one walk is left.  Let $O_k$ be the set of occupied
stars at time $\sigma_k$, and fix $K\ge1$.  Each window $[\rho_k,\sigma_k]$ starts at
a stopping time, so the windows with $k\le K$ are all good with probability
$1-O(Kn^{-1/2})$.  Suppose that they are.  At time $\sigma_k$ each star in $O_k$ holds
one walk.  Until one of these walks moves to another hub they use arrows from
disjoint sets of vertices, so up to time $\rho_{k+1}$ they are independent walks.
Therefore $(\rho_{k+1}-\sigma_k)/(2n)$ and the move at time $\rho_{k+1}$ have,
jointly, in the limit the law of the first jump of independent walks on $H$ started
from the vertices in $O_k$, wherever in their stars the walks are at time $\sigma_k$.
In the window that follows, the walk that has moved merges with the walk of the star
that it has entered, if there is one, and no other walk changes its star.  So
$O_{k+1}$ is what the coalescing walks on $H$ occupy after this jump.  By the strong
Markov property and induction, the sets $O_k$ and the times
$(\rho_{k+1}-\sigma_k)/(2n)$, up to $k=K$, converge in law to the successive states
and holding times of the coalescing walks on $H$.

If the walks on $G_n$ have merged by time $\sigma_K$, say at the stage $k\le K$, then
$\rho_k\le C_n\le\sigma_k$, because two stars are occupied before time $\rho_k$.  So
$C_n$ differs from $\sum_{j<k}(\rho_{j+1}-\sigma_j)$ by at most $(K+1)\sqrt n=o(n)$.
The probability that the coalescing walks on $H$ need more than $K$ jumps tends to $0$
as $K\to\infty$, since $H$ is finite and connected.  Letting first $n\to\infty$ and
then $K\to\infty$ we get $C_n/(2n)\to C_H$ in distribution.

\emph{Means.}  By Theorem~\ref{thm:main} and \eqref{eq:paths}, $\E C_n$ is at most
$2(N_n-1+r^2)(r+1)=O(n)$, and coalescing walks from a subset of the vertices merge
no later.  So for a suitable constant $\gamma$ we have
$\P(C_n>\gamma nk)\le2^{-k}$ for all $k$ and $n$.  Thus $C_n/(2n)$ is uniformly
integrable and $\E C_n/(2n)\to\E C_H$.

\emph{Steps.}  As in Section~\ref{sec:graphs}, let the steps of the voter model happen
at the times of an independent Poisson process with rate $N_n$, and let $U_n$ be the
time at which it reaches consensus.  Then $U_n$ has the law of $C_n$, and given
$\cT_n$ it is a sum of $\cT_n$ independent exponential variables with mean $1/N_n$.
So $\E\cT_n=N_n\,\E C_n$ and
$\E(U_n-\cT_n/N_n)^2=\E\cT_n/N_n^2=\E C_n/N_n=O(1)$.  Hence $U_n/(2n)$ and
$\cT_n/(2nN_n)$ have the same mean, and their difference tends to $0$ in $L^2$.

\emph{The examples.}  For $r=2$ the two walks merge at the first jump, which has rate
$1/\alpha_1+1/\alpha_2$.  On the complete graph with all $\alpha_i=1$, $k$ walks merge
at rate $k(k-1)$, so $\E C_H=\sum_{k=2}^r\frac1{k(k-1)}=1-\frac1r$, and $2nN_n\sim
\frac2rN_n^2$.
\end{proof}

\section*{Formal proofs}

The following results have also been proved in the proof assistant Lean~4 with its library
Mathlib: Theorems~\ref{thm:main}, \ref{thm:graphs} and~\ref{thm:kemeny}, the values on the
complete graph after Theorem~\ref{thm:main}, Remark~\ref{rem:initial}, the inequality in
Proposition~\ref{prop:pair}, Propositions~\ref{prop:kwalks}, \ref{prop:one}
and~\ref{prop:any}, and what we say there about the best constants.  The formal statements are
about the random processes themselves.  Two facts that we use are proved there as well: the mean
coalescence time is the mean time to consensus in the voter model in which all opinions are
different at the start, and the theorem of Micchelli and Willoughby.  No axioms are used beyond
the three standard ones of Lean, and a second, independent checker (nanoda) has accepted the
proofs.  Not formalized are the results of Section~\ref{sec:nonrev}, the identity and the case of
equality in Proposition~\ref{prop:pair}, Proposition~\ref{prop:barbell}, the propositions of
Section~\ref{sec:sharp}, and Theorem~\ref{thm:double}.
The Lean files are at \url{https://github.com/ZackaryLoevseth/coalescence-lean}.

\section*{Use of AI tools}

I designed the AI orchestration, including the instructions and verification
steps used throughout the research.  Claude found most of the proofs and wrote
the initial text, while GPT found several additional proofs.  Each proof was
independently reviewed by the model that did not find it, and two of the new
proofs were also reviewed by Gemini.  Claude developed the formal proofs in
Lean.  I personally read, verified and understood every part of the paper,
including the mathematical arguments and their conclusions.

In detail, Anthropic's Claude found the proofs of
Theorems~\ref{thm:main}, \ref{thm:graphs} and~\ref{thm:nonrev} and of
Propositions~\ref{prop:kwalks}, \ref{prop:one}, \ref{prop:any}
and~\ref{prop:barbell}.
OpenAI's GPT found the proofs of Theorem~\ref{thm:double} and of
Propositions~\ref{prop:pair}, \ref{prop:three} and~\ref{prop:equal}, the chain in
Proposition~\ref{prop:false}, and a proof of Theorem~\ref{thm:kemeny} with the constant
$150$, which Claude shortened and improved to $50$.
The proofs that Google's Gemini also reviewed are those of
Propositions~\ref{prop:one} and~\ref{prop:any}.  Claude and Gemini compared the
statements proved in Lean with those of this paper.
Proposition~\ref{prop:drift} was also tested in high-precision arithmetic on
$24{,}000$ random chains.
I wrote the first paragraph of the introduction, the paragraph on version~2 and
the first paragraph of this section; Claude wrote the rest of the text.

\end{document}